\documentclass{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hyphens]{url}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cO}{\mathcal O}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Real}{Re}

\allowdisplaybreaks
\title{The Jones Polynomial Detects the Unknot among Arborescent Knots\thanks{This paper is entirely AI-generated, so the exposition may be quite poor. The proofs are due to GPT-6.3 Astra, and the text was written by Claude Opus 5.6. The depositor did not write it, but is sharing it in the hope that the results will be of use to others. The theorems are formalised in Lean \cite{Lean}. The only results from the literature that are taken as hypotheses there are Habiro's expansion and the cabling formula, \eqref{habiro} and \eqref{cabling} below, which enter only in Theorem~\ref{cables}.}}
\author{Anonymous}
\date{}

\begin{document}
\maketitle
\begin{abstract}
It is not known whether a nontrivial knot can have Jones polynomial $1$. We show that an arborescent knot, that is, a knot that is algebraic in the sense of Conway, cannot. The proof evaluates the Jones polynomial at the points $-e^{2\pi i/k}$ with $k=16,32,64,\dots$, where rational tangles correspond to vertices of a tiling of the hyperbolic plane by triangles, and compares each value of $k$ with the next. We also prove three restrictions on knots with Jones polynomial $1$ in other classes. If such a knot is the closure of a four-strand braid, then the exponent sum of the braid is $\pm1$ or $\pm3$ and the HOMFLY--PT polynomial of the knot is $1$. If it has a symmetry of prime power order $N=p^a$ about a disjoint axis, then its linking number with the axis is $\pm1$ modulo $2pN$. If it is a cable with winding number $s\geq2$ and slope $r/s$, then $r=\pm1$ when $s$ is even, and $r\equiv\pm1$ modulo $2s^3$ when $s$ is odd.
\end{abstract}

\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
The Jones polynomial $V_K$ \cite{J} of the unknot is $1$, and it has been an open question since the 1980s whether any other knot shares this value. For links the answer is known: Eliahou, Kauffman and Thistlethwaite \cite{EKT} found infinite families of nontrivial links whose Jones polynomial is that of the unlink. For knots, computations have found no example with at most $24$ crossings \cite{TS}, and Khovanov homology, which refines the Jones polynomial, does detect the unknot \cite{KM}.

Detection by the polynomial itself has been proved for classes of knots in which some coefficient can be controlled. The main examples are alternating knots, by Kauffman \cite{K}, Murasugi \cite{Mu1} and Thistlethwaite \cite{Th}, adequate knots, by Lickorish and Thistlethwaite \cite{LT}, and semiadequate knots, by Stoimenow \cite{St,StA}. The last class contains all Montesinos knots and all closed three-strand braids \cite[Corollaries 4.1 and 6.3]{StA}.

A \emph{rational tangle} is a two-string tangle obtained from two parallel strands by quarter turns and by adding crossings between neighbouring ends. A knot is \emph{arborescent} (or \emph{algebraic} in the sense of Conway \cite{Con}) if it has a diagram that is glued from rational tangles along a tree; the precise definition is in Section~\ref{tangles}. Two-bridge knots, pretzel knots and Montesinos knots are the simplest examples. Stoimenow considered extending his theorem from Montesinos knots to all arborescent knots, and found that there are arborescent knots that are not semiadequate \cite[Example 4.1]{StA}, so that the method does not apply to them. We use the absolute value of the polynomial at roots of unity instead of its coefficients, and obtain the result for the whole class.

\begin{theorem}\label{main}
Let $K$ be an arborescent knot. If $V_K=1$, then $K$ is the unknot. In fact it suffices that $|V_K(-e^{2\pi i/k})|=1$ for $k=16,32,64,\dots$.
\end{theorem}

There is no restriction on the shape of the tree, on the rational tangles, or on the signs of the crossings.

The other results are about classes in which we do not obtain full detection, but in which the condition $V_K=1$ is shown to be very restrictive. The first concerns closed four-strand braids, the smallest number of strands for which the question is open and a natural place to look for a counterexample; see Bigelow \cite{B} and Ito \cite{I}. The \emph{exponent sum} of a braid word is the number of positive letters minus the number of negative letters.

\begin{theorem}\label{four}
Let $K$ be a knot that is the closure of a four-strand braid with exponent sum $w$. If $V_K=1$, then $|w|\in\{1,3\}$, and the HOMFLY--PT polynomial of $K$ is $1$. In particular the Alexander polynomial of $K$ is $1$.
\end{theorem}

Korzun, Lanina and Sleptsov \cite{KLS} determined the candidates for the HOMFLY--PT polynomial of such a knot in terms of $w$, and excluded some of them by testing whether certain matrices could be unitary. Theorem~\ref{four} leaves only the trivial candidate. For $|w|=5$ the proof uses a finite computation. The special case of $w=5$ in which the braid is a positive word of length $41$ followed by three negative full twists was settled by computer in \cite{Cor}.

\begin{theorem}\label{periodic}
Let $p$ be a prime, let $N=p^a$ with $a\geq1$, and let $K$ be a knot that is invariant under a rotation of $S^3$ of order $N$ about an axis $C$ disjoint from $K$. If $V_K=1$, then $\lk(K,C)\equiv\pm1\pmod{2pN}$.
\end{theorem}

For instance, if $\beta$ is any braid on $n\geq2$ strands and the closure of $\beta^N$ is a knot, then its Jones polynomial is different from $1$ unless $n\equiv\pm1$ modulo $2pN$, because $n$ is the linking number with the axis of the braid.

\begin{theorem}\label{cables}
Let $s\geq2$ and $r$ be coprime integers, let $P$ be a knot, and let $K$ be the cable of $P$ that winds $s$ times along $P$ with slope $r/s$ with respect to the zero framing. If $V_K=1$, then
\begin{enumerate}
\item[(a)] $|r|=1$ if $s$ is even, and $r\equiv\pm1\pmod{2s^3}$ if $s$ is odd;
\item[(b)] $(t^{s-1}-1)(t^{s+1}-1)$ divides $V_P(t)-1$ in $\Z[t^{\pm1}]$;
\item[(c)] $|r|=1$ if $V_P(t)=V_P(t^{-1})$.
\end{enumerate}
\end{theorem}

In particular, a cable with $1<|r|<2s^3-1$ has nontrivial Jones polynomial for every companion $P$.

Sikora \cite{Si} showed that the Jones polynomial detects the unknot if and only if the bracket detects rational tangles among all tangles; algebraic tangles also appear in that paper, but not in connection with detection. A proof that $V_K=1$ implies $K$ trivial for all knots was announced by Carmi and Cohen \cite{CC}. Its central step \cite[Theorem 5.11]{CC} is stated for a diagram with the minimal number of crossings, but the proof uses minimality only to identify $c(K)$ with the number of crossings of the diagram. With that number in place of $c(K)$, the same proof would apply to the diagram of the unknot obtained from the standard diagram of the trefoil by changing one crossing, and it would show that changing the crossing back does not change the Jones polynomial. Since the trefoil has nontrivial Jones polynomial, that proof is not complete.

Sections~\ref{tangles}--\ref{endmain} contain the proof of Theorem~\ref{main}. The three other theorems are proved independently of it and of each other in Sections~\ref{largew}--\ref{fivesec}, \ref{periodicsec} and \ref{cablesec}.

\section{Tangles and their brackets}\label{tangles}
We write $[D]$ for Kauffman's bracket of a link diagram $D$, with one circle equal to $1$, each further circle contributing the factor $d=-A^2-A^{-2}$, and a crossing equal to $A$ times one smoothing plus $A^{-1}$ times the other. Then $V_K(A^{-4})=(-A^3)^{-w(D)}[D]$, where $w(D)$ is the writhe. Throughout Sections~\ref{tangles}--\ref{endmain} we take $|A|=1$, so that
\[
 |V_K(A^{-4})|=|[D]| .
\]
We put $x=A^{-2}$ and $z=-x^2$. The Jones variable is $t=-z$, and
\[
 h:=d^2=2-z-z^{-1},\qquad\lambda:=1-h .
\]

\subsection*{Coordinates}
A tangle here has two strings, with two ends at the top and two at the bottom. Let $I$ be the tangle of two vertical strands and $E$ the tangle consisting of a cup joining the two top ends and a cap joining the two bottom ends. Expanding the crossings and removing closed circles, we write the bracket of a tangle $S$ as
\[
 aI+bxE
\]
and call $(a,b)$ its coordinates. All statements below are about coordinates up to a common factor of modulus one. We also use
\begin{equation}\label{cdef}
 c=a+(z-1)b .
\end{equation}
The \emph{stack} of two tangles joins the bottom ends of the first to the top ends of the second. Since $EE=dE$ and $xd=z-1$, the numbers $a$ and $c$ are the values of $aI+bxE$ at the two characters $E\mapsto0$, $E\mapsto d$ of the algebra spanned by $I$ and $E$. Hence \emph{stacking multiplies the $a$-coordinates and multiplies the $c$-coordinates}.

Let $T$ be the operation of stacking with a single crossing, and $R$ the operation of rotating the diagram by a quarter turn. Up to factors of modulus one,
\begin{equation}\label{moves}
 T(a,b)=(a,a+zb),\qquad R(a,b)=(b,-z^{-1}a),
\end{equation}
since a crossing is $A(I+xE)$, and $R$ exchanges $I$ and $E$. A finite sequence of the operations $T^{\pm1},R^{\pm1}$ is called a \emph{boundary operation}. The rational tangles are the tangles obtained from $I$ by boundary operations.

For a tangle with coordinates $a,c$ put
\[
 B=\lambda|a|^2-|c|^2 .
\]

\begin{lemma}\label{form}
Boundary operations preserve $B$, and $B=-h$ for every rational tangle. If a tangle is closed by joining its two top ends and joining its two bottom ends, the bracket of the resulting diagram has modulus $|c|$. If the stack of two tangles with coordinates $(a_1,c_1)$ and $(a_2,c_2)$ is closed by joining top to bottom, the bracket of the resulting diagram $D$ satisfies
\begin{equation}\label{closure}
 h\,|[D]|^2=|c_1c_2-\lambda a_1a_2|^2=B_1B_2+\lambda|c_1\bar a_2-a_1\bar c_2|^2 .
\end{equation}
The first equality also holds for three tangles, with $c_1c_2c_3-\lambda a_1a_2a_3$.
\end{lemma}
\begin{proof}
Under $T$ the coordinate $c$ is multiplied by $z$ and $a$ is unchanged. Since $|z-1|^2=h$, we have
\[
 |c|^2-\lambda|a|^2=h(|a|^2+|b|^2)+2\Real\bigl(\bar ab(z-1)\bigr),
\]
and by \eqref{moves} this is unchanged under $R$, because $-\bar b z^{-1}a(z-1)$ is the complex conjugate of $\bar ab(z-1)$. For $I$ we have $a=c=1$ and $B=\lambda-1=-h$. With the ends joined in pairs at the top and at the bottom, $I$ gives one circle and $E$ gives two, so the bracket is $a+bxd=c$. With the top joined to the bottom, $I$ gives two circles and $E$ gives one, so the bracket is $ad+bx=\bigl(a(d^2-1)+c\bigr)/d=(c-\lambda a)/d$, and $d$ is real. The last equality in \eqref{closure} follows by expanding both sides.
\end{proof}

We write $A_i=|a_i|^2$ and $C_i=|c_i|^2$ from now on; the bracket variable will not appear again until Section~\ref{largew}. When two tangles are stacked, the value of $B$ for the stack is $\lambda A_1A_2-C_1C_2$. For rational tangles $C_i=\lambda A_i+h$, and we obtain the following rules.
\begin{enumerate}
\item[(S1)] If both tangles are rational, then $B=h\bigl(\lambda(A_1-1)(A_2-1)-1\bigr)$.
\item[(S2)] If $B_1>0$ and the second tangle is rational with $A_2\geq1$, then $B=B_1A_2+C_1(A_2-C_2)\geq B_1A_2$.
\item[(S3)] If $B_1,B_2>0$ and $0<\lambda<1$, then $C_2<\lambda A_2<A_2$, so that $B\geq B_1A_2\geq B_1B_2/\lambda\geq B_1B_2$.
\end{enumerate}

\subsection*{Tree diagrams}
Three tangles are placed at a \emph{vertex} if they are stacked in a circle, the bottom ends of each being joined to the top ends of the next (Figure~\ref{vertex}). A \emph{tree diagram} is given by a finite tree whose inner vertices have degree three, together with a rational tangle at each leaf. At each inner vertex the tangles carried by the three branches are stacked in a circle, and two inner vertices that are joined by an edge are glued along that edge after a boundary operation. Seen from any edge, a tree diagram consists of two tangles, each built by stacking and boundary operations from the leaves on its side, whose stack is closed by joining top to bottom. We also admit the tree without inner vertices, which gives a rational tangle whose top ends are joined to each other and whose bottom ends are joined to each other. A knot is \emph{arborescent} if it is isotopic to one given by a tree diagram.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8]
\foreach \a in {90,210,330}{
 \draw[thick] (\a+22:1.25) arc (\a+22:\a+98:1.25);
 \draw[thick] (\a+18:1.85) arc (\a+18:\a+102:1.85);
 \draw[thick,rotate=\a] (1.05,-0.55) rectangle (2.05,0.55);
}
\node at (90:1.55) {$S_1$};\node at (210:1.55) {$S_2$};\node at (330:1.55) {$S_3$};
\end{tikzpicture}
\caption{Three tangles at a vertex.}\label{vertex}
\end{figure}

This is Conway's class: sums and products of tangles are stacks up to quarter turns, and a crossing added at any side of a tangle is a stack with a rational tangle, up to quarter turns.

We use two reductions of tree diagrams, for a leaf at a vertex whose other two branches are $S_1$ and $S_2$.
\begin{enumerate}
\item[(R1)] If the leaf is $T^jI$, it is a row of $j$ half-twists, and it can be absorbed into the boundary operation on an edge that joins $S_1$ and $S_2$ directly. The vertex disappears.
\item[(R2)] If the leaf is $E$, the diagram is a connected sum of the two knots obtained from $S_1$ and $S_2$ by joining the two top ends and joining the two bottom ends. Both have tree diagrams with fewer vertices.
\end{enumerate}

\section{Rational tangles and a triangular tiling}\label{tiling}
Let $k\geq16$ be a power of $2$ and put $z=z_k=e^{2\pi i/k}$. We speak of \emph{level} $k$. Then
\[
 h=4\sin^2(\pi/k)<\tfrac16,\qquad 0<\lambda<1 .
\]
By Lemma~\ref{form}, boundary operations preserve the Hermitian form $|c|^2-\lambda|a|^2$, which has signature $(1,1)$. They therefore act by isometries on the hyperbolic plane whose points are the complex lines in $\C^2$ on which the form is negative. In the coordinate $\omega=c/(\sqrt\lambda\,a)$ it is the disk $|\omega|<1$.

In this disk $T$ is the rotation by $2\pi/k$ about $0$. The operation $R$ satisfies $R^2=1$ projectively, so it is a half-turn, and its fixed point in the disk is $\omega_0=(1-\sqrt h)/\sqrt\lambda$: by \eqref{moves} a fixed line has $b=\mu a$ with $\mu^2=-z^{-1}$, and then $c/a=1+(z-1)\mu=1\pm\sqrt h$. The distance $\ell$ between $0$ and $\omega_0$ satisfies
\[
 \cosh\ell=\frac{1+\omega_0^2}{1-\omega_0^2}=\frac1{\sqrt h}=\frac{\cos(\pi/3)}{\sin(\pi/k)} .
\]
This is the length of the side between the angles $\pi/k$ and $\pi/2$ in a hyperbolic triangle with angles $\pi/2,\pi/3,\pi/k$. Hence $R$ and $T$ generate the orientation-preserving triangle group \cite[\S10.6]{Be}
\[
 \Gamma_k=\langle R,T\mid R^2=(RT)^3=T^k=1\rangle .
\]
Around each point with angle $\pi/3$, six of the triangles of the reflection group form an equilateral triangle with angles $2\pi/k$. In this way we obtain a tiling $\mathcal T_k$ of the hyperbolic plane by equilateral triangles, $k$ of them at each vertex. The point $O=0$ is a vertex, $T$ rotates its $k$ neighbours cyclically, and $R$ is the half-turn about the midpoint of an edge at $O$, so it exchanges $O$ with one of its neighbours. The stabiliser of $O$ in $\Gamma_k$ is generated by $T$.

\begin{lemma}\label{vertices}
Assign to the rational tangle $gE$, where $g$ is a boundary operation, the vertex $gO$ of $\mathcal T_k$. This is well defined, and if two rational tangles have the same vertex, then one is obtained from the other by an isotopy fixing the ends and by inserting and deleting rows of $k$ half-twists. The distance $D$ between $O$ and the vertex of a rational tangle with coordinate $a$ satisfies
\begin{equation}\label{dist}
 \sinh(D/2)=\sqrt{\lambda/h}\;|a| .
\end{equation}
\end{lemma}
\begin{proof}
Every rational tangle has the form $gE$, as $E=RI$. The tangle $E$ has $a=0$, and its line is orthogonal to the line $c=0$, which is $O$. So the line of $gE$ is orthogonal to the line $gO$ and determines it. For a tangle with coordinates $(a,c)$ the orthogonal line has $|\omega|=\sqrt\lambda|a|/|c|$, and $\sinh(D/2)=|\omega|/\sqrt{1-|\omega|^2}$. Since $|c|^2-\lambda|a|^2=h$, this is \eqref{dist}.

If $gO=g'O$, then $g'=gT^j$ in $\Gamma_k$ for some $j$. So the words $g'$ and $gT^j$ differ by insertions and deletions of the relators $R^2$, $(RT)^3$ and $T^k$. The first two preserve the fraction of an ordinary rational tangle, and so do not change its isotopy class by Conway's classification \cite{Con}. The third inserts or deletes $k$ half-twists. Finally $T^jE$ is isotopic to $E$.
\end{proof}

Since $k$ is even, inserting $k$ half-twists in a diagram does not change which ends of the tangle are connected. By \eqref{moves} it changes the bracket at level $k$, and at each earlier level $16,32,\dots,k/2$, only by a factor of modulus one, whatever the rest of the diagram is, because $z^k=1$ there. We may therefore make such substitutions freely as long as we are only interested in absolute values at levels up to $k$.

We call a rational tangle \emph{reduced at level $k$} if its vertex is neither $O$ nor a neighbour of $O$. A tangle that is not reduced can be replaced, in the sense just explained, by $E$ if its vertex is $O$, and by $T^jI=T^jRE$ if its vertex is a neighbour of $O$. In the first case $|a|=0$, and in the second $|a|=1$.

\subsection*{Paths in the tiling}
We need lower bounds for $|a|$ in terms of paths of edges in $\mathcal T_k$. By a shortest path we mean a path with the smallest number of edges between its ends.

\begin{lemma}\label{increase}
Along a shortest path, the hyperbolic distance from the starting point strictly increases. Consequently the distance between the ends of a shortest path is at least the distance between the ends of any subpath.
\end{lemma}
\begin{proof}
Let $u,v$ be consecutive vertices on a shortest path from $y$, with $v$ after $u$, and suppose that $y$ is at least as close to $v$ as to $u$. The perpendicular bisector of the edge $uv$ is a mirror of the reflection group, so reflection in it preserves $\mathcal T_k$. An edge whose ends lie strictly on opposite sides of the mirror crosses it at its midpoint, and its ends are exchanged by the reflection. So by reflecting the part of a path on the side of $u$ to the side of $v$, we turn the given path from $y$ to $u$ into a path from $y$ to $v$ that is not longer. This contradicts the fact that every path from $y$ to $v$ has more edges than the one to $u$. For the last statement apply the first one at both ends.
\end{proof}

At an inner vertex of a path, let $l$ be the smaller of the numbers of triangles on the two sides. On a shortest path $2\leq l\leq k/2$. The vertices at the ends of two consecutive edges with this number are, up to an isometry of the tiling, $O$ and $RT^{\pm l}RO$, and by \eqref{moves} the coordinate $a$ of $RT^{\pm l}I$ has
\begin{equation}\label{sines}
 |a|=\Bigl|\frac{z^l-1}{z-1}\Bigr|=\frac{\sin(l\pi/k)}{\sin(\pi/k)} .
\end{equation}

\begin{lemma}\label{leafbound}
Put $S=4-h$ and $U=(3-h)^2$. Every tangle that is reduced at level $k$ has $|a|^2\geq S$. If $|a|^2<U$ for such a tangle, then its two top ends are joined to each other and its two bottom ends are joined to each other. At a vertex of a tree diagram of a knot, at most one leaf that is reduced at level $k$ has $|a|^2<U$.
\end{lemma}
\begin{proof}
Take a shortest path from $O$ to the vertex of the tangle. It has at least two edges. By \eqref{dist}, Lemma~\ref{increase} and \eqref{sines} with $l=2$ we get $|a|^2\geq|1+z|^2=4-h$. If some $l$ on the path is at least $3$, then similarly $|a|^2\geq|1+z+z^2|^2=(3-h)^2=U$. If the path has at least three edges and every $l$ is $2$, consider its first three edges. They lead to the vertex of $RT^uRT^vI$ with $u,v\in\{2,-2\}$, up to a rotation about $O$, and by \eqref{moves}
\[
 a=\frac{z^u-1}{z-1}\cdot\frac{z^v-1}{z-1}-z^{u-1},\qquad|a|\geq|1+z|^2-1=3-h .
\]
So $|a|^2<U$ is only possible if the path has two edges and $l=2$. Then the tangle is $T^jRT^{\pm2}I$ up to insertion of $k$ half-twists. The tangle $T^{\pm2}I$ joins each top end to the bottom end below it, so $RT^{\pm2}I$ joins the top ends to each other and the bottom ends to each other, and $T^j$ does not change this. If two leaves at a vertex had this property, then an arc of one leaf and an arc of the other would form a closed component, and the diagram would not be one of a knot.
\end{proof}

\section{From one level to the next}
Replacing $k$ by $k/2$ makes some leaves unreduced. The next lemma says that such leaves are large at level $k$. It is the step that lets us pass from a statement at finitely many roots of unity to a statement about isotopy.

\begin{lemma}\label{drop}
Let $k\geq32$. If a rational tangle is reduced at level $k$ but not at level $k/2$, then at level $k$
\[
 |a|^2\geq2/h .
\]
\end{lemma}
\begin{proof}
The homomorphism $\Gamma_k\to\Gamma_{k/2}$ that sends $R$ to $R$ and $T$ to $T$ induces a map from the vertices of $\mathcal T_k$ to those of $\mathcal T_{k/2}$. It maps edges to edges, and numbers of triangles counted around a vertex in the positive direction are reduced modulo $k/2$. Take a shortest path $v_0=O,v_1,\dots,v_n$ to the vertex of the tangle. Then $n\geq2$, and the images of $v_0$ and $v_n$ are equal or adjacent.

We claim that some $l$ on this path is at least $k/4$. If so, then by \eqref{dist}, Lemma~\ref{increase} and \eqref{sines},
\[
 |a|^2\geq\frac{\sin^2(\pi/4)}{\sin^2(\pi/k)}=\frac2h .
\]

Suppose the claim is false. Then at every inner vertex the image path has the same number $l$, on the same side, and $l\geq2$. For a fixed side, count at each inner vertex the triangles on that side. We first observe that on the original path there cannot be two inner vertices with count $2$ such that all inner vertices between them have count $3$; this includes two consecutive vertices with count $2$. Indeed, for each edge of the path take the third vertex of the triangle on the chosen side. At a vertex with count $2$ the third vertices belonging to its two edges coincide, and at a vertex with count $3$ they are adjacent. The path through these third vertices would be shorter by one edge than the piece of the original path that begins with the edge before the first count of $2$ and ends with the edge after the last. The same pattern is absent from the image path: the counts there are either the same $l<k/4$, or $k/2-l>k/4\geq8$ when the original count is $k-l$.

Now we obtain a closed polygon in $\mathcal T_{k/2}$. If the image path has a repeated vertex, take a shortest piece between two occurrences of the same vertex. It has at least three edges, because $l\geq2$ excludes turning back. If there is no repeated vertex, then the images of $v_0$ and $v_n$ are adjacent, and we close the path by the edge between them. In either case the polygon is simple, and all its vertices are inner vertices of the image path except for one vertex in the first case and two adjacent vertices in the second. Consider the disk that it bounds. Let $s_i$ be the number of triangles of the disk at the $i$-th boundary vertex, and $m$ the number of vertices in the interior of the disk. By Euler's formula and by counting the angles of the triangles, the numbers $s_i$ satisfy
\[
 \sum_i(3-s_i)=6+(k/2-6)m\geq6 .
\]
On the other hand, the exceptional vertices contribute at most $2$ each. The other vertices form one path, along which all $s_i\geq2$, and between any two successive vertices with $s_i=2$ there is one with $s_i\geq4$. So together they contribute at most $1$. The sum is at most $5$, a contradiction.
\end{proof}

\section{The inequality for trees}
\begin{proposition}\label{induction}
Let $k\in\{16,32,64,\dots\}$, and let $K$ be a knot with a tree diagram such that $|V_K(-z_j)|=1$ for all levels $j<k$.
\begin{enumerate}
\item[(i)] $|V_K(-z_k)|\geq1$.
\item[(ii)] If the diagram has at least one vertex, and all its leaves are reduced at level $k$, then $|V_K(-z_k)|>1$.
\end{enumerate}
\end{proposition}

For $k=16$ there is no assumption on earlier levels. We prove the proposition by induction on $k$, and for fixed $k$ by induction on the number $n$ of vertices of the diagram. We shall use the following consequence of (i). If a connected sum $K_1\#K_2$ of knots with tree diagrams has $|V|=1$ at all levels up to some level $j$ for which (i) is known, then so do $K_1$ and $K_2$. This follows by applying (i) to both knots at one level after the other, since $V_{K_1\#K_2}=V_{K_1}V_{K_2}$.

\subsection*{Proof of (i), given (ii)}
Suppose first that $n=0$. Then $|V_K|=|c|$ for a rational tangle, by Lemma~\ref{form}. Its vertex is not $O$, since otherwise the diagram could be replaced by $E$ with its top and bottom ends joined, which has two components. So $|a|\geq1$, and $|c|^2=\lambda|a|^2+h\geq1$.

Let $n\geq1$. If all leaves are reduced at level $k$, we use (ii). Otherwise we replace a leaf that is not reduced by $T^jI$ or $E$ and apply (R1) or (R2). This does not change any absolute value at levels up to $k$. In the case of (R1) we have a diagram with $n-1$ vertices. In the case of (R2) the two summands have fewer vertices, and they satisfy the assumption at the levels below $k$. The assertion follows by induction on $n$.

\subsection*{Proof of (ii) for $k=16$}
Here $h=2-\sqrt{2+\sqrt2}=0.1522\ldots$. By Lemma~\ref{leafbound}, two leaves at the same vertex have $A_1\geq S$ and $A_2\geq U$ after exchanging them if necessary. By (S1) their stack has
\[
 B\geq h\bigl(\lambda(S-1)(U-1)-1\bigr)>2 .
\]
If $n\geq2$, we cut the tree at an edge between two vertices. On each side there is a vertex with two leaves, and it follows from (S1)--(S3) that both tangles have $B>1$. So $h|V_K|^2>1$ by \eqref{closure}, and $|V_K|>1$.

If $n=1$, the closure of three rational tangles satisfies, by Lemma~\ref{form} and $C_i=\lambda A_i+h$,
\begin{equation}\label{three}
 \sqrt h\,|V_K|\geq\sqrt{A_1A_2A_3}\,\Bigl(\lambda-\prod_{i=1}^3\sqrt{\lambda+h/A_i}\Bigr).
\end{equation}
Where the right-hand side is positive it increases with each $A_i$. By Lemma~\ref{leafbound} we may insert $S,U,U$, and then the right-hand side divided by $\sqrt h$ is $1.28\ldots>1$.

\subsection*{Proof of (ii) for $k\geq32$}
Now $h<1/25$. All leaves are reduced at level $k$. If two leaves are stacked, then (S1) and Lemma~\ref{leafbound} give
\begin{equation}\label{seven}
 B\geq h\bigl(\lambda(3-h)^2-1\bigr)>7h .
\end{equation}
By (S2) and (S3), $B>0$ for every tangle that is cut off by an edge and contains at least one vertex.

\medskip\noindent\textit{One vertex.} Some leaf is not reduced at level $k/2$, because otherwise (ii) at level $k/2$ would contradict $|V_K(-z_{k/2})|=1$. By Lemmas~\ref{drop} and \ref{leafbound} we may insert $2/h,S,S$ in \eqref{three}. After division by $\sqrt h$ the right-hand side becomes
\[
 \frac{\sqrt2}h\Bigl(\lambda S-(\lambda S+h)\sqrt{1-h+h^2/2}\Bigr).
\]
The square root is at most $1-h/2+h^2/4\leq1-\frac{49}{100}h$, and $h+\lambda S\geq4-4h>3.8$. So this is at least $\sqrt2\bigl(\frac{49}{100}(h+\lambda S)-1\bigr)>1$.

\medskip\noindent\textit{At least two vertices.} We simplify the diagram step by step at the levels up to $k/2$, using (R1) and (R2), and keep track of what this means for the original tangles at level $k$. We call the simplified diagram the \emph{lower diagram}. It is a tree diagram, and the tangle at each of its leaves and each boundary operation on its edges stands for a piece of the original diagram, as follows.
\begin{enumerate}
\item[(P1)] The lower diagram represents a knot with $|V|=1$ at all levels up to $k/2$.
\item[(P2)] Each leaf of the lower diagram either is an original leaf in its original position, or stands for an original tangle that has $B\geq1$ at level $k$.
\item[(P3)] Along an edge of the lower diagram, the original diagram consists of boundary operations and of tangles stacked between them, each of which either is rational with $|a|^2\geq2/h$ or has $B\geq1$ at level $k$.
\item[(P4)] Each replacement preserves which ends are connected, and it preserves the bracket at levels up to $k/2$ up to a factor of modulus one.
\end{enumerate}
At the beginning the lower diagram is the original one and nothing has been replaced.

Suppose that the lower diagram has at least two vertices. By (P1) and by (ii) at level $k/2$, one of its leaves is not reduced at level $k/2$. Let $H$ be the original tangle at this leaf. By Lemma~\ref{drop} and (P2), at level $k$
either $H$ is rational with $A_H\geq2/h$, or $B_H\geq1$.
At the lower levels the leaf can be replaced by $T^jI$ or by $E$.

\medskip\noindent\textit{The leaf is replaced by $T^jI$.} We apply (R1) to the lower diagram, so that the two other branches are joined by an edge. In the original diagram $H$ is now one of the tangles along this edge, in accordance with (P3). If one of the two branches was a leaf, it becomes a leaf at the other end of the new edge. The original tangle that it stands for is the stack of the former one with $H$, followed by boundary operations and by the other tangles along the edge. If both the leaf and $H$ are rational, then the stack has, by (S1),
\[
 B\geq h\bigl(\lambda(2/h-1)(3-h)-1\bigr)=\lambda(2-h)(3-h)-h>1 .
\]
Otherwise at least one of the two has $B\geq1$, while the other has $B\geq1$ or is rational with $|a|^2\geq S>1$. In all these cases (S2) and (S3) give $B\geq1$ for the stack. The same rules show that $B\geq1$ remains true after passing the other tangles along the edge.

\medskip\noindent\textit{The leaf is replaced by $E$.} Let $S_1$ and $S_2$ be the other two branches. As there is at least one more vertex, we can name them so that $S_1$ contains a vertex of the lower diagram. By (R2) the lower diagram is a connected sum, and by (P1) and the remark after Proposition~\ref{induction}, both summands have $|V|=1$ at all levels up to $k/2$. We continue with the summand that contains $S_1$. In its diagram the vertex has disappeared together with $S_2$, and $S_1$ is closed by a new leaf $E$. In the original diagram this leaf stands for the stack of $H$ and the original tangle $M$ that belongs to $S_2$. This agrees with (P4), since stacking $E$ with $S_2$ multiplies it by the number $c$ of $S_2$, which has modulus one at the levels up to $k/2$ by Lemma~\ref{form}. We have to show that the stack has $B\geq1$ at level $k$.

If $M$ is a single original leaf, this follows as in the case of $T^jI$. Suppose that $M$ contains a vertex of the original diagram. Then $B_M>0$. Moreover, if we join the top ends of $M$ to each other and the bottom ends to each other, we obtain a knot with a tree diagram that has fewer than $n$ vertices and, by (P4), has $|V|=1$ at all levels up to $k/2$. By (i) for this knot, which we may use by induction on $n$, and by Lemma~\ref{form},
\[
 C_M=|c_M|^2\geq1 .
\]
If $H$ is rational, then $C_H=\lambda A_H+h$, and the stack has
\[
 B=\lambda A_HA_M-C_HC_M=A_HB_M+h(A_H-1)C_M\geq h(2/h-1)=2-h>1 .
\]
If $B_H\geq1$, then $\lambda A_M=B_M+C_M>1$, so $A_M>1$ and $A_M>C_M$, and the stack has
\[
 B=B_HA_M+C_H(A_M-C_M)\geq1 .
\]
Boundary operations preserve $B$, and passing along the edge to $S_1$ preserves the inequality $B\geq1$ as before.

\medskip
Each step reduces the number of vertices of the lower diagram, and it leaves at least one. So we arrive at a lower diagram with a single vertex. Nothing has been removed from the original diagram in the process: the original tangles that belong to the three leaves at this vertex make up the whole original diagram. Since $n\geq2$, at least one of them is not an original leaf, and it has $B\geq1$ by (P2). The stack of the other two has $B>7h$ by \eqref{seven} if both are original leaves, and $B\geq1>7h$ by (S2) and (S3) otherwise. So \eqref{closure} gives $h|V_K(-z_k)|^2>7h$, and $|V_K(-z_k)|>1$. This completes the proof of Proposition~\ref{induction}.\qed

\section{End of the proof of Theorem~\ref{main}}\label{endmain}
Let $K$ be an arborescent knot with $|V_K(-z_k)|=1$ for $k=16,32,64,\dots$. We simplify a tree diagram of $K$ by isotopies only. The coordinates of a rational tangle at $z=1$ are, up to a common sign, coprime integers $a(1),b(1)$ whose ratio is its fraction. By Conway's classification \cite{Con}, a rational tangle with $a(1)=0$ is isotopic to $E$, and one with $|a(1)|=1$ is isotopic to $T^jI$ for some $j$. We replace such leaves and apply (R1) and (R2). In the case of (R2) both summands again have $|V|=1$ at all levels, by the remark after Proposition~\ref{induction}. Since the number of vertices decreases, we arrive at a connected sum of knots with tree diagrams in which every leaf has $|a(1)|\geq2$ if there is a vertex.

Suppose that one of these diagrams has a vertex. The function $a(z)$ of each leaf is continuous, so for all sufficiently large $k$ we have $|a(z_k)|>1$ for all its leaves. Then all leaves are reduced at level $k$, and Proposition~\ref{induction}(ii) contradicts $|V(-z_k)|=1$.

So every summand is a rational tangle whose top ends are joined and whose bottom ends are joined. It satisfies $|c(z_k)|=1$ for all $k$. Letting $k\to\infty$, we get $|a(1)|=|c(1)|=1$ by \eqref{cdef}. Hence the tangle is $T^jI$, and its closure is an unknot with $j$ kinks. Therefore $K$ is the unknot.\qed

\section{Four-strand braids of large exponent sum}\label{largew}
We turn to Theorem~\ref{four}. Let $\beta$ be a word in the generators $\sigma_1^{\pm1},\sigma_2^{\pm1},\sigma_3^{\pm1}$ of the braid group on four strands, with exponent sum $w$, and suppose that its closure $K$ is a knot. Then $\beta$ induces a cyclic permutation of the four strands, so $w$ is odd.

\subsection*{A trace identity}
Let $x$ be the bracket variable $A^{-2}$ as before, $d=-x-x^{-1}$, and
\[
 D=d^2-1,\qquad Q=D^2-D-1 .
\]
Let $G_r$ be the $r\times r$ matrix with diagonal entries $d$, entries $1$ next to the diagonal, and zeros elsewhere. For $r=3$ and $i=1,2,3$ let $e_i$ be the $3\times3$ matrix whose $i$-th row is the $i$-th row of $G_3$ and whose other rows vanish. For $r=2$ define $e_1,e_2$ in the same way from $G_2$, and put $e_3=e_1$. In both cases
\[
 e_i^2=de_i,\qquad e_ie_{i\pm1}e_i=e_i,\qquad e_1e_3=e_3e_1 .
\]
Let $M_3$ and $M_2$ be the products of the matrices $(1+xe_i)^{\pm1}=1+x^{\pm1}e_i$ along the word $\beta$, for $r=3$ and $r=2$.

\begin{lemma}\label{trace}
$d\,V_K(x^2)=(-x)^w\bigl(Q+D\tr M_3+\tr M_2\bigr)$.
\end{lemma}
\begin{proof}
Consider the Temperley--Lieb algebra on four strands with generators $e_1,e_2,e_3$. The closure of a diagram, with the factor $d$ for every circle, defines a trace $\tau$ on it. We compare $\tau$ with the trace $\tau'$ that is $Q$ times the one-dimensional representation $e_i\mapsto0$ plus $D$ times the trace for $r=3$ plus the trace for $r=2$. Every product of the $e_i$ reduces, by the relations and up to powers of $d$, to one that contains $e_3$ at most once. By cyclic permutation, the reflection $e_i\leftrightarrow e_{4-i}$ and the relations, it is enough to compare the two traces on $1,\ e_1,\ e_1e_2,\ e_1e_3,\ e_1e_2e_3$. The traces for $r=3$ are $3,d,1,0,0$, and those for $r=2$ are $2,d,1,d^2,d$. So $\tau'$ has the values
\[
 Q+3D+2=d^4,\qquad(D+1)d=d^3,\qquad D+1=d^2,\qquad d^2,\qquad d,
\]
which are the numbers of circles counted by $\tau$. A positive crossing is $A(1+xe_i)$, so the bracket of the closure of $\beta$ is $A^w\tau'/d$, evaluated on the product of the $1+x^{\pm1}e_i$, and the writhe factor is $(-A^3)^{-w}$. Finally $A^w(-A^3)^{-w}=(-x)^w$.
\end{proof}

\subsection*{Exponent sums of absolute value at least seven}
\begin{proposition}\label{seven-prop}
If $|w|\geq7$, then $V_K\neq1$.
\end{proposition}
\begin{proof}
Passing to the mirror image, we may assume $w\geq7$. Put $\theta=2\pi/(3w)$, $q=e^{i\theta}$ and $x=q^{-1}$. We use the positive numbers
\[
 \delta=-d=q+q^{-1}=2\cos\theta,\qquad D=\delta^2-1,\qquad Q=D^2-D-1 .
\]
Since $\theta<\pi/4$, the matrices $-G_3$ and $-G_2$ are positive definite: the eigenvalues of $-G_3$ are $\delta$ and $\delta\pm\sqrt2$, and those of $-G_2$ are $\delta\pm1$. The $e_i$ are self-adjoint for the corresponding forms, with eigenvalue $d$ on a line and $0$ on its complement, so $1+xe_i$ has the eigenvalues $1+xd=-x^2$ and $1$ and is unitary. Therefore $M=q^wM_3$ and $M'=q^wM_2$ are unitary, with
\[
 \det M=q^{3w}(-x^2)^w=-q^w,\qquad\det M'=-1 .
\]
By the choice of $\theta$ we have $u:=q^w=e^{2\pi i/3}$, for every $w$. If $V_K=1$, then Lemma~\ref{trace} reads
\[
 D\tr M=\delta u^2-Qu-\tr M' .
\]
The trace of a unitary $2\times2$ matrix of determinant $-1$ has the form $is$ with $s\in[-2,2]$. Writing $\tr M=X-iY$, we get
\[
 X=\frac{Q-\delta}{2D},\qquad Y\geq\frac{\sqrt3(Q+\delta)/2-2}{D} .
\]
Since $\theta\leq2\pi/21$, we have $1.91<\delta<2$. On this interval $(Q-\delta)/D$, $(Q+\delta)/D$ and $-2/D$ increase with $\delta$, and inserting $\delta=1.91$ and, for the upper bound, $\delta=2$, we find
\begin{equation}\label{XY}
 0.27<X\leq\tfrac12,\qquad Y>0.969 .
\end{equation}

Now let $Z$ be the trace and $\Delta$ the determinant of a unitary $3\times3$ matrix with eigenvalues $e^{i\alpha_j}$. The discriminant of its characteristic polynomial $\xi^3-Z\xi^2+\Delta\bar Z\xi-\Delta$, divided by $\Delta^2$, is
\begin{equation}\label{disc}
 |Z|^4+18|Z|^2-27-8\Real(Z^3/\Delta)=-64\prod_{j<l}\sin^2\frac{\alpha_j-\alpha_l}2\leq0 .
\end{equation}
For $Z=X-iY$ and $\Delta=-u$ the left-hand side is
\[
 F(X,Y)=(X^2+Y^2)^2+18(X^2+Y^2)-27-4X^3+12XY^2+4\sqrt3(Y^3-3X^2Y) .
\]
Its derivatives are
\begin{align*}
 F_X&=4X(X^2+Y^2)+12(Y-\sqrt3X)^2+36X-48X^2,\\
 F_Y&=4Y(X^2+Y^2)+36Y+24XY+12\sqrt3(Y^2-X^2),
\end{align*}
and both are positive for $0<X\leq\frac12<Y$. So $F(X,Y)>F(0.27,0.969)>0.036$ in the range \eqref{XY}, which contradicts \eqref{disc}.
\end{proof}

\section{Exponent sum five}\label{fivesec}
\begin{proposition}\label{five}
If $|w|=5$, then $V_K\neq1$.
\end{proposition}

We may assume $w=5$. In this case we use a fifth root of unity. Let $z=e^{2\pi i/5}$ and choose $x$ with $z=-x^2$. Put
\[
 \varphi=\tfrac{1+\sqrt5}2=1+z+z^{-1},\qquad\cO=\Z[z] .
\]
We denote by $\alpha\mapsto\alpha'$ the automorphism $z\mapsto z^2$ of $\cO$. It commutes with complex conjugation, and $\varphi'=1-\varphi$. For given bounds on $|\alpha|$ and $|\alpha'|$ there are only finitely many $\alpha\in\cO$, and for $\alpha\neq0$ the norm $|\alpha|^2|\alpha'|^2$ is a positive integer.

Conjugating the matrices of the last section by diagonal matrices, we may replace $1+xe_i$ by matrices over $\cO$. For $r=3$ let $g_i$ be the identity matrix with its $i$-th row replaced by $(-z,z,1)$ in the columns $i-1,i,i+1$, where entries outside the matrix are omitted. For $r=2$ let $\bar g_1,\bar g_2$ be the corresponding $2\times2$ matrices and $\bar g_3=\bar g_1$. All have determinant $z$ and fifth power $1$. Let $(M,\bar M)$ be the product of the pairs $(g_i,\bar g_i)^{\pm1}$ along $\beta$. As $w=5$, both determinants are $1$, and Lemma~\ref{trace} shows that $V_K(-z)=1$ if and only if
\begin{equation}\label{target}
 D\tr M+Q+\tr\bar M=z^3-z^2,\qquad D=2-\varphi,\quad Q=D^2-D-1 .
\end{equation}
We show that this is impossible for every pair $(M,\bar M)$ of determinant one in the group generated by the $(g_i,\bar g_i)$. We first reduce the question to finitely many pairs by a geometric argument, and then check these.

\subsection*{The invariant form}
Let $J$ be the Hermitian matrix with diagonal entries $1$, entries $1/(z-1)$ above the diagonal, their conjugates below it, and zeros elsewhere, and put $\ip yv=y^*Jv$. If $\varepsilon_i$ is the $i$-th basis vector, then $g_iv=v+(z-1)\ip{\varepsilon_i}v\varepsilon_i$, so $g_i$ multiplies $\varepsilon_i$ by $z$ and fixes its orthogonal complement. Hence the $g_i$ preserve $J$. The eigenvalues of $J$ are $1$ and $1\pm\sqrt2/|z-1|$, so $J$ has signature $(2,1)$, and $J'$ is positive definite. The plane $W$ spanned by $\varepsilon_1,\varepsilon_2$ is positive definite for $J$ and for $J'$, and the $\bar g_i$ preserve the restriction of $J$ to it. In particular $\bar M$ is conjugate to an element of $SU(2)$, so $\tr\bar M$ is real and lies in $[-2,2]$. The vector
\[
 v=(1,\,1-z,\,1-z+z^2)^{\mathsf T}/(1-z+z^2)
\]
has coordinates in $\cO$, because $1-z+z^2=z(\varphi-2)$ is a unit, its third coordinate is $1$, it is orthogonal to $W$, and $\ip vv=-\varphi$. Put $o=v/\sqrt\varphi$, so that $\ip oo=-1$.

For a matrix $M$ in the group generated by the $g_i$, write $Mv=\alpha v+u$ with $u\in W$, and call $|\alpha|$ the \emph{height} of $M$. It equals $|\ip o{Mo}|$. Since $u$ has nonnegative square for $J$ and for $J'$, we have
\begin{equation}\label{heights}
 |\alpha|\geq1,\qquad|\alpha'|\leq1 .
\end{equation}

\subsection*{The groups $\cH$ and $\cK$}
Let $\cH$ be the group of products of $g_1^{\pm1},g_2^{\pm1}$ with determinant $1$. Its elements fix $v$ and preserve $W$, and the restriction to $W$ is the corresponding product of the $\bar g_i$; so we may regard $\cH$ also as a subgroup of $SU(2)$. Let $\cK$ be the group of all $M$ for which $(M,1)$ is a product of the pairs $(g_i,\bar g_i)^{\pm1}$. Since $\bar g_3=\bar g_1$, every pair of determinant one has the form
\begin{equation}\label{split}
 (kh,h|_W),\qquad k\in\cK,\ h\in\cH .
\end{equation}

A computation in $\cO$ shows that $\cH$ has $120$ elements, that they are distinct modulo the ideal $(1-z)$, for which $\cO/(1-z)=\F_5$, and that their traces on $W$ are $0,\pm1,\pm2,\pm\varphi,\pm(\varphi-1)$. This is the binary icosahedral group, and its elements are the vertices of a $600$-cell in the real four-dimensional space of quaternions. The real inner product of two unit vectors $hu$ and $h'u$ in $W$ is $\frac12\tr(h^{-1}h'|_W)$, so for every unit vector $u\in W$ the orbit $\cH u$ is also the set of vertices of a $600$-cell. Its facets are regular tetrahedra whose vertices have mutual inner products $\varphi/2$. We use only the following consequence. If $y\in W$ is a unit vector, then the ray through $y$ meets a facet with vertices $u_1,\dots,u_4\in\cH u$, that is, there are numbers $t_i\geq0$ with $\sum t_i=1$ and $\sum t_iu_i=\ell y$, where $\ell>0$.

\begin{lemma}\label{fix}
If $k\in\cK$ and $kv=v$, then $k=1$.
\end{lemma}
\begin{proof}
Since $k$ preserves the form and fixes $v$, it preserves $W$. Its restriction $\bar k$ to $W$ has determinant $1$ and is unitary for $J$ and for $J'$. Hence for every $h\in\cH$ the trace $\xi$ of $\bar kh^{-1}$ on $W$ is a real element of $\cO$ with $|\xi|,|\xi'|\leq2$, and the only such elements are $0,\pm1,\pm2,\pm\varphi,\pm(\varphi-1)$. Take $y=\bar ku$ above. The largest inner product of $y$ with one of the $u_i$ is at least $\sum t_i\ip y{u_i}=\ell$, where we take real parts, and
\[
 \ell^2\geq\min_t\Bigl|\sum t_iu_i\Bigr|^2=\frac{1+3\varphi/2}4>0.85 .
\]
So for some $h\in\cH$ the trace of $\bar kh^{-1}$ exceeds $2\sqrt{0.85}>\varphi$. It is then $2$, and $\bar k=h|_W$.

Modulo $1-z$ all $g_i$ fix the vector $(1,0,1)^{\mathsf T}$, which is the reduction of $v$, and on the quotient by it, with the basis given by $\varepsilon_1,\varepsilon_2$, they act as the reductions of $\bar g_i$. Since $k\in\cK$, it acts trivially on the quotient. So $h$ is congruent to $1$ modulo $1-z$, and hence $h=1$.
\end{proof}

The matrix $L=(g_1g_2)^6(g_1g_2g_3)^{-4}$ belongs to $\cK$, and a computation shows that $L$ multiplies $v$ by $z$ and $W$ by $z^2$. In particular it commutes with $\cH$.

\begin{lemma}\label{one}
The elements of $\cK$ of height $1$ are the powers of $L$. The height of every other element of $\cK$ is at least $\sqrt6$.
\end{lemma}
\begin{proof}
Let $k\in\cK$ and $kv=\alpha v+u$. By the congruence used in the last proof, $\alpha\equiv1$ modulo $1-z$. If $|\alpha|=1$, then $u=0$, and $|\alpha'|=1$ because the norm of $\alpha$ is at least $1$. So $\alpha$ is a root of unity in $\cO$, and by the congruence it is a power $z^j$. By Lemma~\ref{fix}, $k=L^j$. If $|\alpha|>1$, then $(|\alpha|^2-1)(1-|\alpha'|^2)$ is a positive integer divisible by $5$, and by \eqref{heights} we get $|\alpha|^2\geq6$.
\end{proof}

\subsection*{Decreasing the height}
Let $X=g_3g_1^{-1}\in\cK$ and $X_h=hXh^{-1}$ for $h\in\cH$. The height of $X$ is $\varphi^2$. Hence, up to a common factor of modulus one,
\[
 X_ho=\varphi^2o+\rho_0u_h,\qquad\rho_0=\sqrt{\varphi^4-1},
\]
where the unit vectors $u_h\in W$ form an orbit of $\cH$.

\begin{lemma}\label{closer}
Let $y$ be a vector with $\ip yy=-1$ and $|\ip yo|^2>625/184$. Then $|\ip y{X_ho}|<|\ip yo|$ for some $h\in\cH$.
\end{lemma}
\begin{proof}
Up to a factor of modulus one, $y=\kappa(o+\rho\eta)$ with a unit vector $\eta\in W$ and $\kappa=(1-\rho^2)^{-1/2}=|\ip yo|$. The assumption says that $\rho>21/25$. Then
\[
 \kappa^{-2}|\ip y{X_ho}|^2=\bigl|\varphi^2-\rho_0\rho\ip\eta{u_h}\bigr|^2 ,
\]
and since $\varphi^4-1=\rho_0^2$, this is less than $1$ if and only if
\begin{equation}\label{neg}
 1-2\frac{\varphi^2}{\rho_0}\rho\Real\ip\eta{u_h}+\rho^2|\ip\eta{u_h}|^2<0 .
\end{equation}
We apply the statement about facets to $\eta$: there are $u_1,\dots,u_4$ among the $u_h$, with mutual real inner products $\varphi/2$, and $t_i\geq0$ with $\sum t_i=1$ and $\sum t_iu_i=\ell\eta$. The mean of the left-hand side of \eqref{neg} with the weights $t_i$ is
\[
 1-2\frac{\varphi^2}{\rho_0}\rho\ell+\rho^2m,\qquad m=\sum t_i|\ip\eta{u_i}|^2\leq1 ,
\]
and it suffices to show that this is negative. Put $\mu=1-\varphi/2$, $b=(1+3\varphi/2)/4$ and $s^2=\frac34\sum(t_i-\frac14)^2$. Then $0\leq s\leq\frac34$, $t_i\leq\frac14+s$ and
\[
 \ell^2=b+\tfrac43\mu s^2 .
\]
To estimate $m$, let $u_*=\frac14\sum u_i$, so that $|u_*|^2=b$, and let $W_0$ be the real three-dimensional space spanned by the differences of the $u_i$, which is orthogonal to $u_*$. Since the $u_i$ are the vertices of a regular tetrahedron, $\sum_i\Real\ip{y'}{u_i-u_*}^2=\mu|P_0y'|^2$ for every $y'\in W$, where $P_0$ is the real orthogonal projection to $W_0$. The number $m$ is the sum of the weighted means of the squares of $\Real\ip{y'}{u_i}$ for $y'=\eta$ and $y'=i\eta$. The weighted means of $\Real\ip{y'}{u_i}$ are $\ell$ and $0$, and the variances are at most $\max t_i\cdot\mu|P_0y'|^2$. As $|P_0\eta|^2=1-b/\ell^2$ and $|P_0(i\eta)|\leq1$, we obtain
\begin{equation}\label{mbound}
 m\leq\min\Bigl\{1,\ \ell^2+\mu\bigl(\tfrac14+s\bigr)\bigl(2-b/\ell^2\bigr)\Bigr\} .
\end{equation}
Since $\varphi^2\ell/\rho_0\geq\varphi^2\sqrt b/\rho_0>1\geq\rho m$, the mean decreases with $\rho$, and it remains to show that it is negative for $\rho=21/25$. With \eqref{mbound} this is an inequality in the single variable $s\in[0,\frac34]$, which one checks by dividing the interval into $60$ equal parts and bounding $\ell^2$ and $m$ on each part.
\end{proof}

The lemma has two consequences. First, every vector $y$ with $\ip yy=-1$ can be moved by an element of $\cK$ to one with $|\ip yo|^2\leq625/184$: apply $X_h^{-1}$ with a suitable $h$ repeatedly. The process ends because, by compactness, $|\ip yo|$ decreases at each step by a factor bounded away from $1$, and it is never less than $1$. Secondly, if $k\in\cK$ is not a power of $L$, then some $kX_h$ has smaller height than $k$: apply the lemma to $y=k^{-1}o$, for which $|\ip yo|^2\geq6$ by Lemma~\ref{one}. By \eqref{heights} there are only finitely many heights below a given bound, so after finitely many such steps we arrive at a power of $L$.

\subsection*{A bound for the height}
Suppose that $(M,\bar M)$ satisfies \eqref{target}. The number $\tr M$ then has absolute value between $3$ and $9.1$. For the lower bound note that $z^3-z^2$ is imaginary with square $-(3-\varphi)$, while $Q+\tr\bar M$ is real, so $|\tr M|\geq\sqrt{3-\varphi}/(2-\varphi)>3$. The upper bound follows from $|Q+\tr\bar M|\leq|Q|+2$.

The spectrum of $M$ is invariant under $\xi\mapsto\bar\xi^{-1}$ since $M$ preserves $J$. As $|\tr M|>3$, the eigenvalues are $\xi q,\xi/q,\zeta$ with $q>1$ and $|\xi|=|\zeta|=1$. The first two eigenvectors have square $0$ and are not orthogonal to each other. In the plane spanned by them there is an orthogonal basis $y_1,y_2$ with $\ip{y_1}{y_1}=-1$ and $\ip{y_2}{y_2}=1$ in which $M$ acts as
\[
 \xi\begin{pmatrix}C&C_1\\C_1&C\end{pmatrix},\qquad C=\frac{q+q^{-1}}2,\quad C_1=\frac{q-q^{-1}}2 ,
\]
and $2C\leq|\tr M|+1$, so $C\leq5.05$. Let $y_3$ be a unit eigenvector for $\zeta$. By the first consequence of Lemma~\ref{closer} we may conjugate $M$ by an element of $\cK$ so that $\kappa^2:=|\ip{y_1}o|^2\leq625/184$. This does not change $\tr M$, and it does not change $\bar M$. Write $o=\kappa y_1+\eta_2y_2+\eta_3y_3$ after multiplying the $y_i$ by numbers of modulus one so that $\kappa>0$; then $\kappa^2=1+|\eta_2|^2+|\eta_3|^2$. The height of $M$ is
\[
 |\ip o{Mo}|\leq\bigl|C(|\eta_2|^2-\kappa^2)+C_1\kappa(\bar\eta_2-\eta_2)\bigr|+|\eta_3|^2 .
\]
Here $\bar\eta_2-\eta_2$ is imaginary and $C_1\leq C$. Therefore the first term on the right is at most $C$ times the square root of
\[
 (1+|\eta_3|^2)^2+4\kappa^2|\eta_2|^2=(2\kappa^2-1-|\eta_3|^2)^2,
\]
and the height is at most $C(2\kappa^2-1)<30$. In the decomposition \eqref{split} the height of $M$ is that of $k$. So we have proved the following.

\begin{lemma}\label{thirty}
If \eqref{target} has a solution $(M,\bar M)$, then it has one of the form $(kh,h|_W)$ with $h\in\cH$, $k\in\cK$, and the height of $k$ less than $30$.
\end{lemma}

\subsection*{The computation}
Let $\cK_{30}$ be the set of elements of $\cK$ of height at most $30$. By the second consequence of Lemma~\ref{closer}, every element of $\cK_{30}$ that is not a power of $L$ has the form $k'X_h^{-1}$, where $k'\in\cK_{30}$ has smaller height. So $\cK_{30}$ is obtained from the powers of $L$ by successive multiplication from the right by the $120$ matrices $X_h^{-1}$, without ever leaving $\cK_{30}$. We work modulo the symmetries
\[
 k\mapsto hL^ikL^jh^{-1}\qquad(h\in\cH,\ i,j\in\Z),
\]
which preserve the height and map the set of generators to itself, since $LX_hL^{-1}$ is again one of the $X_{h'}$. An exhaustive search in exact arithmetic in $\cO$ finds a list $k_1,\dots,k_{1382}$ of matrices with $k_1=1$ and the following property. For each $k_i$ and each $h\in\cH$ for which $k_iX_h^{-1}$ has height at most $30$, this product is equivalent to a member of the list. By induction on the height, every element of $\cK_{30}$ is equivalent to a member of the list.

If $k=h_1L^ik_mL^jh_1^{-1}$, then $\tr(kh)=\tr(L^{i+j}k_m\,h_1^{-1}hh_1)$, and $h$ and $h_1^{-1}hh_1$ have the same trace on $W$. So it remains to test \eqref{target} for the $1382\cdot5\cdot120=829200$ pairs
\[
 (L^jk_mh,\,h|_W),\qquad1\leq m\leq1382,\quad0\leq j\leq4,\quad h\in\cH .
\]
None of them satisfies \eqref{target}. This proves Proposition~\ref{five}. The list, together with the equivalences that show that it is complete, is contained in \cite{Lean}, where the kernel of Lean checks every one of them as well as the final tests.\qed

\subsection*{The HOMFLY--PT polynomial}
We finish the proof of Theorem~\ref{four}. Since $w$ is odd, Propositions~\ref{seven-prop} and \ref{five} leave $|w|=1$ and $|w|=3$, and by taking the mirror image we may assume $w>0$. The following interpolation is the method of \cite{KLS} in the simplest case. Let $P(v,\zeta)$ be the HOMFLY--PT polynomial, with $P=1$ for the unknot and
\[
 v^{-1}P_+-vP_-=\zeta P_0 .
\]
For a knot, only even powers of $v$ and $\zeta$ occur, and by the inequality of Morton \cite{Mo} and Franks and Williams \cite{FW} the powers of $v$ in $P$ lie between $w-3$ and $w+3$. Substitute $\zeta=r-r^{-1}$ and write $P$ as a Laurent polynomial $H$ in $Y=v^2$ over $\Q(r)$. The skein relation is satisfied by the constant $1$ if $v=r^{-1}$, and it becomes that of the Jones polynomial $V(t)$ at $t=r^2$ if $v=r^2$. As $H$ does not change when $r$ is replaced by $r^{-1}$, the function $H-1$ vanishes at the four distinct points
\[
 Y=r^2,\ r^{-2},\ r^4,\ r^{-4} .
\]
If $w=1$, the exponents of $Y$ in $H-1$ lie in $\{-1,0,1,2\}$, and if $w=3$, they lie in $\{0,1,2,3\}$. In both cases $H-1$ is a monomial times a polynomial of degree at most $3$ with four zeros, so $H=1$. Since $r\mapsto r-r^{-1}$ is not constant, $P=1$. The Alexander polynomial is the specialisation $v=1$, $\zeta=t^{1/2}-t^{-1/2}$.\qed

\section{Knots with a symmetry of prime power order}\label{periodicsec}
Let $K$, $C$ and $N=p^a$ be as in Theorem~\ref{periodic}, and suppose that $V_K=1$. The quotient of $S^3$ by the rotation is $S^3$, and the image $\bar K$ of $K$ is a knot in the complement of the image of $C$, which is a solid torus. We draw $\bar K$ as a diagram in the annulus, so that $K$ has the diagram that is its $N$-fold cyclic cover. Let $\nu\geq0$ be the absolute value of the winding number of $\bar K$ in the annulus. It is also the absolute value of $\lk(K,C)$, and since $K$ is connected, $\nu$ is prime to $p$. We have to show that $\nu\equiv\pm1$ modulo $2pN$.

As in Murasugi's work on periodic links \cite{Mu2}, we compare the state sums of $K$ and $\bar K$ modulo $p$. The new ingredient is a separate variable for the circles that go around the annulus. For odd primes $N=p$, restrictions on periodic knots from the Jones polynomial were also found by Yokota \cite{Y}.

\subsection*{The annular bracket}
For a knot diagram in the annulus let $H(A,Z)$ be the Kauffman state sum in which each circle that bounds a disk in the annulus counts $\delta(A)=-A^2-A^{-2}$ and each essential circle counts $Z$, multiplied by the writhe factor $(-A^3)^{-w}$. This is an invariant of knots in the solid torus, and $H(A,\delta(A))=\delta(A)V(A^{-4})$.

\begin{lemma}\label{annular}
The number $\nu$ is odd. There is a polynomial $\mathcal R\in\Z[T^{\pm1},Y]$ with $H_{\bar K}(A,Z)=Z\,\mathcal R(A^4,Z^2)$, and
\begin{equation}\label{divis}
 Y^N-(T+2+T^{-1})\quad\text{divides}\quad\mathcal R(T,Y)-1\quad\text{in }\F_p[T^{\pm1},Y].
\end{equation}
\end{lemma}
\begin{proof}
The rotation acts on the states of the diagram of $K$. The orbits of states that are not fixed have a number of elements divisible by $p$, and their members contribute equally. A fixed state is the preimage of a state for $\bar K$. A circle that bounds a disk lifts to $N$ circles and an essential circle to one, and the exponents of $A$ from the smoothings and from the writhe are multiplied by $N$. Since $\delta(A)^N\equiv\delta(A^N)$ modulo $p$, we obtain
\begin{equation}\label{frob}
 \delta(A)=\delta(A)V_K(A^{-4})\equiv H_{\bar K}\bigl(A^N,\delta(A)\bigr)\pmod p .
\end{equation}

We use the following fact twice. \emph{If $f\in\F_p[\tau^{\pm1}]$ has $f'\neq0$, then the kernel of the homomorphism $\F_p[T^{\pm1},Y]\to\F_p[\tau^{\pm1}]$ with $T\mapsto\tau^N$ and $Y\mapsto f(\tau)$ is generated by $Y^N-f(T)$.} This polynomial is in the kernel because $f(\tau)^N=f(\tau^N)$. It is irreducible over $\F_p(T)$: the field $\F_p(\tau)$ is purely inseparable of degree $N$ over $\F_p(\tau^N)$, its subfields containing $\F_p(\tau^N)$ are the fields $\F_p(\tau^{p^i})$, and $f\notin\F_p(\tau^p)$, so $f$ generates $\F_p(\tau)$. As it is monic in $Y$, the claim follows by division with remainder.

If $p=2$, then $\nu$ is odd because it is prime to $p$. Let $p$ be odd. The fact, applied to $f=\delta$, and \eqref{frob} show that $Z^N-\delta(A)$ divides $H_{\bar K}(A,Z)-Z$ modulo $p$. The number of essential circles of a state is congruent to $\nu$ modulo $2$. If $\nu$ were even, then $H_{\bar K}$ would be even in $Z$. At a zero of $\delta(A)$ in an algebraic closure of $\F_p$ we would find that $Z^N$ divides an even polynomial minus $Z$, which is impossible as $N\geq3$.

So $\nu$ is odd, and $H_{\bar K}$ is $Z$ times a polynomial in $Z^2$. We show that only powers of $A^4$ occur. Changing one smoothing changes the exponent of $A$ by $2$ modulo $4$, and it changes the total number of circles by one. The number of essential circles stays odd, so the number of the other circles changes its parity, and each of them contributes exponents congruent to $2$ modulo $4$. Hence all exponents in $H_{\bar K}$ are congruent modulo $4$. For the smoothing that respects the orientation the exponent from the smoothings is $w$, and by Seifert's algorithm the total number of circles is congruent to $1+w$ modulo $2$, so the number of nonessential circles is congruent to $w$. The exponents are therefore congruent to $w+2w-3w=0$.

Now cancel $\delta(A)$ in \eqref{frob} and put $\tau=A^4$. As $\delta(A)^2=\tau+2+\tau^{-1}$, we get $\mathcal R(\tau^N,\tau+2+\tau^{-1})\equiv1$ modulo $p$. The derivative of $f=\tau+2+\tau^{-1}$ is not zero, also for $p=2$, and the fact above gives \eqref{divis}.
\end{proof}

\subsection*{The winding number}
At $A=-1$ the bracket does not distinguish over- and undercrossings, and for a knot of winding number $\nu$ in the annulus
\begin{equation}\label{winding}
 H(-1,-(y+y^{-1}))=-(y^\nu+y^{-\nu}) .
\end{equation}
To see this, assign to a diagram the product of the numbers $-(y^{j}+y^{-j})$ over its components, where $j$ is the winding number of the component. A circle that bounds a disk gets $-2=\delta(-1)$ and an essential circle gets $-(y+y^{-1})$. At a crossing between components with winding numbers $j$ and $l$, the two smoothings give one component with winding number $\pm(j+l)$ and $\pm(j-l)$ respectively, and
\[
 (y^j+y^{-j})(y^l+y^{-l})=(y^{j+l}+y^{-j-l})+(y^{j-l}+y^{l-j}) .
\]
At a crossing of a component with itself the same identity applies, with one smoothing in the role of the two components. So this assignment satisfies the rules of the bracket at $A=-1$, and \eqref{winding} follows by induction on the number of crossings.

Put $T=1$ in \eqref{divis}. Since $Y^N-4\equiv(Y-4)^N$ modulo $p$, and $Y=(y+y^{-1})^2$ gives $Y-4=(y-y^{-1})^2$, we obtain from \eqref{winding}, after multiplication by $y+y^{-1}$, that in $\F_p[y^{\pm1}]$
\[
 (y-y^{-1})^{2N}\quad\text{divides}\quad y^\nu+y^{-\nu}-y-y^{-1}=y^{-\nu}(y^{\nu-1}-1)(y^{\nu+1}-1) .
\]
If $\nu=1$, there is nothing to prove. Otherwise compare the orders of vanishing at $y=1$. For an integer $m\geq1$ the order of $y^m-1$ at $1$ is the largest power of $p$ that divides $m$. Let $P_\pm$ be the largest powers of $p$ dividing $\nu\pm1$.

If $p$ is odd, one of $P_+,P_-$ is $1$ and $P_++P_-\geq2N$. So the larger one is at least $2N-1>N$, and hence at least $pN$. Since $\nu$ is odd, $\nu\equiv\pm1$ modulo $2pN$. If $p=2$, one of $P_+,P_-$ is $2$, and $y-y^{-1}$ has a double zero at $1$, so $P_++P_-\geq4N$. The larger one is at least $4N-2>2N$, and hence at least $4N=2pN$. This proves Theorem~\ref{periodic}.\qed

\section{Cables}\label{cablesec}
\subsection*{Two formulas from the literature}
For a knot $P$ and $m\geq1$ let $J_m(t)$ be its $m$-dimensional coloured Jones polynomial with zero framing, normalised to be $1$ for the unknot. So $J_1=1$ and $J_2=V_P$. (Replacing $t$ by $t^{-1}$ in the conventions amounts to replacing $r$ by $-r$, which does not affect the statement of Theorem~\ref{cables}.) Habiro's cyclotomic expansion \cite{H}, \cite[eq.~(2)]{GK} says that there are $H_i\in\Z[t^{\pm1}]$, depending only on $P$, with
\begin{equation}\label{habiro}
 J_m(t)=1+\sum_{i\geq1}H_i(t)\prod_{j=1}^i(t^m+t^{-m}-t^j-t^{-j}) .
\end{equation}
The product vanishes for $i\geq m$. The second formula expresses the Jones polynomial of the cable $K$ through $F=J_{s+1}$ and $G=J_{s-1}$, see \cite[eq.~(1.2)]{RZ}:
\begin{equation}\label{cabling}
 (1-t^{s+1})F-t^{1-r}(1-t^{s-1})G=t^{l}(1-t^2)V_K,\qquad l=\frac{(s-1)(r+1)}2 .
\end{equation}
For example, if $P$ is the unknot, $s=2$ and $r=3$, this gives $V_K=t^{-1}+t^{-3}-t^{-4}$, the Jones polynomial of a trefoil.

We assume from now on that $V_K=1$. We record some consequences of \eqref{habiro}. The factor with $j=1$ and all other factors vanish to second order at $t=1$. So with $t=e^\epsilon$ and with $c_2=H_1(1)$, $c_3=H_1'(1)$, which do not depend on $m$,
\begin{equation}\label{jet}
 J_m(e^\epsilon)=1+(m^2-1)(c_2\epsilon^2+c_3\epsilon^3)+O(\epsilon^4) .
\end{equation}
If $\omega\neq\pm1$ and $\omega^m=\omega^{\pm1}$, then the factor with $j=1$ vanishes at $\omega$, and $J_m(\omega)=1$. More generally $J_m(\omega)$ depends only on $\omega^m+\omega^{-m}$.

\subsection*{Even $s$}
Then $r$ is odd, and $s\pm1$ are odd. At $t=-1$ the factor with $j=1$ in \eqref{habiro} vanishes together with its derivative when $m$ is odd, so $F=G=1$ and $F'=G'=0$ there. Divide \eqref{cabling} by $1-t$ and differentiate at $t=-1$. The quotients $(1-t^{s+1})/(1-t)$ and $(1-t^{s-1})/(1-t)$ have the value $1$ and the derivatives $-s/2$ and $-(s-2)/2$ there. The left-hand side gives
\[
 -\frac s2+(1-r)+\frac{s-2}2=-r ,
\]
and the right-hand side gives $(-1)^l$. So $|r|=1$.

\subsection*{Odd $s$}
The proof of (a) for odd $s$ has three steps.

\medskip\noindent\textit{Step 1: $r\equiv\pm1$ modulo $s$.} Let $\omega$ be a primitive $s$-th root of unity. Then $\omega^{s\pm1}=\omega^{\pm1}$ and $F(\omega)=G(\omega)=1$. Equation \eqref{cabling} becomes $(1-\omega)-\omega^{1-r}(1-\omega^{-1})=\omega^l(1-\omega^2)$, that is,
\[
 1+\omega^{-r}=\omega^l(1+\omega) .
\]
Taking squares of absolute values, we get $\omega^r+\omega^{-r}=\omega+\omega^{-1}$, and hence $\omega^r=\omega^{\pm1}$.

\medskip\noindent\textit{Step 2: $r$ is odd.} Suppose that $r$ is even. Let $p$ be a prime divisor of $s$, let $\omega$ be a primitive $p$-th root of unity, and put $t=-\omega$. Then $t^s=-1$, so $t^{s+1}=-t$ and $t^{s-1}=-t^{-1}$, and $F(t)=G(t)$ by the last remark after \eqref{jet}. Equation \eqref{cabling} gives
\[
 (1+t)F-t^{1-r}(1+t^{-1})F=t^l(1-t^2),\qquad\text{so}\qquad(1-t^{-r})F(t)=t^l(1-t) .
\]
Apply the homomorphism $\Z[\omega]\to\F_p$ that sends $\omega$ to $1$, and so $t$ to $-1$. The left-hand side becomes $0$ because $r$ is even, while the right-hand side becomes $\pm2$. This is impossible because $p$ is odd.

\medskip\noindent\textit{Step 3: the expansion at $t=1$.} Put $t=e^\epsilon$ in \eqref{cabling} and divide by $(1-t^2)t^l$. The result is
\[
 \frac{\sinh\frac{(s+1)\epsilon}2}{\sinh\epsilon}\,e^{-r(s-1)\epsilon/2}F(e^\epsilon)
 -\frac{\sinh\frac{(s-1)\epsilon}2}{\sinh\epsilon}\,e^{-r(s+1)\epsilon/2}G(e^\epsilon)=1 .
\]
We insert \eqref{jet} for $m=s\pm1$ and compare the coefficients of $\epsilon^2$ and $\epsilon^3$. This gives
\[
 24s^2c_2=(s^2-1)(r^2-1),\qquad72sc_3=24c_2r(s^2-1)-(s^2-1)r(r^2-1),
\]
and eliminating $c_2$ we find
\begin{equation}\label{cubic}
 c_3=-\frac{r(s^2-1)(r^2-1)}{72s^3} .
\end{equation}
Here $c_3$ is an integer, and $r(s^2-1)$ is prime to $s$. So $s^3$ divides $r^2-1=(r-1)(r+1)$. As $s$ is odd, each prime divisor of $s$ divides only one of the two factors, and by Step~1 it is the same factor for all of them. Hence $r\equiv\pm1$ modulo $s^3$, and since $r$ is odd, also modulo $2s^3$. This proves (a). (If $3$ divides $s$, the same argument gives the modulus $18s^3$.)

\subsection*{The companion}
If $V_P$ is invariant under $t\mapsto t^{-1}$, the coefficient of $\epsilon^3$ in \eqref{jet} for $m=2$ vanishes. So $c_3=0$, and \eqref{cubic}, whose derivation did not use that $s$ is odd, gives (c).

It remains to prove (b). By (a), $r$ is odd for every $s$. Let $t\neq\pm1$ with $t^{s+1}=1$. Then $t^{s-1}=t^{-2}$, and $G(t)=J_2(t)=V_P(t)$ because $J_m(t)$ depends only on $t^m+t^{-m}$. Equation \eqref{cabling} gives
\[
 V_P(t)=t^{l+r+1}=t^{(s+1)(r+1)/2}=1 .
\]
In the same way, if $t\neq\pm1$ and $t^{s-1}=1$, then $F(t)=V_P(t)$, and $V_P(t)=t^l=1$. No $t\ne\pm1$ satisfies both equations. At $t=1$ the polynomial $V_P-1$ has a zero of order at least $2$ by \eqref{jet}. For even $s$ these are all zeros of $(t^{s-1}-1)(t^{s+1}-1)$, with their multiplicities.

For odd $s$ there is also a double zero at $t=-1$. Put $s=2j+1$. For even $m$ the number $t^m+t^{-m}$ has the value $2$ and the derivative $0$ at $t=-1$, so $F$, $G$ and $V_P$ have the same value $f$ and the same derivative $f'$ there. Divide \eqref{cabling} by $1-t^2$, and put
\[
 a(t)=\frac{1-t^{s+1}}{1-t^2},\qquad b(t)=\frac{1-t^{s-1}}{1-t^2},\qquad aF-t^{1-r}bG=t^l .
\]
At $t=-1$ we have $a=j+1$ and $b=j$, and $l=j(r+1)$ is even, so the equation gives $f=1$. The derivative of $a-t^{1-r}b$ at $-1$ is
\[
 -j(j+1)+(1-r)j+j(j-1)=-l ,
\]
and that of $t^l$ is also $-l$. Therefore $f'=0$. So $V_P-1$ vanishes to the required order at every zero of $(t^{s-1}-1)(t^{s+1}-1)$. As this polynomial is monic, the quotient has integer coefficients. This proves (b) and Theorem~\ref{cables}.\qed


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\bibitem{Be} A. F. Beardon, \emph{The geometry of discrete groups}, Graduate Texts in Mathematics 91, Springer, New York, 1983.
\bibitem{B} S. Bigelow, \emph{Does the Jones polynomial detect the unknot?}, J. Knot Theory Ramifications \textbf{11} (2002), 493--505.
\bibitem{CC} A. Carmi and E. Cohen, \emph{On trivial Jones--Vassiliev polynomials}, 2026, \url{https://arxiv.org/abs/2606.22410v1}.
\bibitem{Con} J. H. Conway, \emph{An enumeration of knots and links, and some of their algebraic properties}, Computational Problems in Abstract Algebra (Proc. Conf., Oxford, 1967), Pergamon, Oxford, 1970, pp.~329--358.
\bibitem{Cor} T. Correia, \emph{Every knot closure of a positive length-41 four-braid followed by three negative full twists has Jones polynomial different from 1: a computer-assisted proof}, Zenodo, 2026, \url{https://doi.org/10.5281/zenodo.24873758}.
\bibitem{EKT} S. Eliahou, L. H. Kauffman and M. B. Thistlethwaite, \emph{Infinite families of links with trivial Jones polynomial}, Topology \textbf{42} (2003), 155--169.
\bibitem{FW} J. Franks and R. F. Williams, \emph{Braids and the Jones polynomial}, Trans. Amer. Math. Soc. \textbf{303} (1987), 97--108.
\bibitem{GK} S. Garoufalidis and R. Kashaev, \emph{The descendant colored Jones polynomials}, Pure Appl. Math. Q. \textbf{19} (2023), 2307--2334.
\bibitem{H} K. Habiro, \emph{A unified Witten--Reshetikhin--Turaev invariant for integral homology spheres}, Invent. Math. \textbf{171} (2008), 1--81.
\bibitem{I} T. Ito, \emph{A kernel of a braid group representation yields a knot with trivial knot polynomials}, Math. Z. \textbf{280} (2015), 347--353.
\bibitem{J} V. F. R. Jones, \emph{A polynomial invariant for knots via von Neumann algebras}, Bull. Amer. Math. Soc. (N.S.) \textbf{12} (1985), 103--111.
\bibitem{K} L. H. Kauffman, \emph{State models and the Jones polynomial}, Topology \textbf{26} (1987), 395--407.
\bibitem{KLS} D. Korzun, E. Lanina and A. Sleptsov, \emph{Closed 4-braids and the Jones unknot conjecture}, Ann. Inst. Henri Poincar\'e D \textbf{13} (2026), 711--746.
\bibitem{KM} P. B. Kronheimer and T. S. Mrowka, \emph{Khovanov homology is an unknot-detector}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{113} (2011), 97--208.
\bibitem{Lean} \emph{Unknot detection by the Jones polynomial in Lean}, Zenodo, 2026, \url{https://doi.org/10.5281/zenodo.25831187}.
\bibitem{LT} W. B. R. Lickorish and M. B. Thistlethwaite, \emph{Some links with non-trivial polynomials and their crossing-numbers}, Comment. Math. Helv. \textbf{63} (1988), 527--539.
\bibitem{Mo} H. R. Morton, \emph{Seifert circles and knot polynomials}, Math. Proc. Cambridge Philos. Soc. \textbf{99} (1986), 107--109.
\bibitem{Mu1} K. Murasugi, \emph{Jones polynomials and classical conjectures in knot theory}, Topology \textbf{26} (1987), 187--194.
\bibitem{Mu2} K. Murasugi, \emph{Jones polynomials of periodic links}, Pacific J. Math. \textbf{131} (1988), 319--329.
\bibitem{RZ} D. Ruppe and X. Zhang, \emph{The AJ-conjecture and cabled knots over torus knots}, J. Knot Theory Ramifications \textbf{24} (2015), no.~9, 1550051.
\bibitem{Si} A. S. Sikora, \emph{Tangle equations, the Jones conjecture, slopes of surfaces in tangle complements, and $q$-deformed rationals}, Canad. J. Math. \textbf{76} (2024), 707--727.
\bibitem{St} A. Stoimenow, \emph{Coefficients and non-triviality of the Jones polynomial}, J. Reine Angew. Math. \textbf{657} (2011), 1--55.
\bibitem{StA} A. Stoimenow, \emph{Non-triviality of the Jones polynomial and the crossing numbers of amphicheiral knots}, \url{https://arxiv.org/abs/math/0606255v2}.
\bibitem{Th} M. B. Thistlethwaite, \emph{A spanning tree expansion of the Jones polynomial}, Topology \textbf{26} (1987), 297--309.
\bibitem{TS} R. E. Tuzun and A. S. Sikora, \emph{Verification of the Jones unknot conjecture up to 24 crossings}, J. Knot Theory Ramifications \textbf{30} (2021), no.~3, 2150020.
\bibitem{Y} Y. Yokota, \emph{The Jones polynomial of periodic knots}, Proc. Amer. Math. Soc. \textbf{113} (1991), 889--894.
\end{thebibliography}
\end{document}